\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Constructive Formalization of Knaster--Tarski Fixed-Point Lattices, Galois Connections, and Closure Operators in Lean 4}
\author{Contributed by Jaden Wong}
\date{December 23, 2026}

\begin{document}
\maketitle

\begin{abstract}
We present a purely constructive, choice-free formalization in Lean~4.37.1 of core order-theoretic fixed-point and adjunction theory over arbitrary universes. Starting from partial orders and complete lattices endowed with arbitrary infima and suprema, we formalize: (i) order duality for complete lattices; (ii) the full Knaster--Tarski theorem establishing that the subtype $\mathrm{Fix}(f)$ of fixed points of any monotone endofunction $f : L \to L$ on a complete lattice is itself a complete lattice; (iii) monotonicity of $\mathrm{lfp}$ and $\mathrm{gfp}$, the rolling rule $f(\mathrm{lfp}(g \circ f)) = \mathrm{lfp}(f \circ g)$, and Galois fixed-point fusion; and (iv) the equivalence between Galois connections $l \dashv u$ and monotone unit/counit pairs, adjoint preservation of arbitrary suprema and infima, induced closure and kernel operators, and the order isomorphism $\mathrm{Fix}(u \circ l) \cong \mathrm{Fix}(l \circ u)$. Notably, the core theorems depend on zero axioms (or only \texttt{propext} where set-comprehension extensionality enters), requiring neither \texttt{Classical.choice} nor \texttt{Quot.sound}.
\end{abstract}


\section{Introduction}
Complete lattices, monotone fixed points, and Galois connections form the mathematical backbone of abstract interpretation, denotational semantics, formal concept analysis, and lattice-theoretic logic \cite{tarski1955,davey2002,cousot1977}. A remarkable feature of Tarski's 1955 fixed-point theorem is that its proof is completely constructive once arbitrary meets and joins are provided: no form of the Axiom of Choice or excluded middle is needed.

This paper presents a self-contained Lean~4.37.1 formalization (\texttt{KnasterTarski.lean}, namespace \texttt{OrderTheory}) that verifies these theorems in full universe polymorphism without external dependencies and without classical choice. The machine-checked verification log and axiom audit are archived in \texttt{anc/verification.log}.

\section{Complete Lattices and Order Duality}

\begin{definition}[Partial Order and Complete Lattice]
A \emph{partial order} $(L, \le)$ is a reflexive, transitive, antisymmetric binary relation on a type $L$. A \emph{complete lattice} extends $(L, \le)$ with operations $\bigwedge, \bigvee : \mathcal{P}(L) \to L$ (where subsets are predicates $S : L \to \mathsf{Prop}$) such that $\bigwedge S$ is the greatest lower bound and $\bigvee S$ is the least upper bound of every $S \subseteq L$.
\end{definition}

\begin{proposition}[Order Duality]
If $(L, \le, \bigwedge, \bigvee)$ is a complete lattice, then its order dual $L^{\mathrm{op}}$ with $a \le^{\mathrm{op}} b \iff b \le a$, $\bigwedge^{\mathrm{op}} S = \bigvee S$, and $\bigvee^{\mathrm{op}} S = \bigwedge S$ is also a complete lattice.
\end{proposition}

\section{The Full Knaster--Tarski Theorem and Fixed-Point Calculi}

Let $L$ be a complete lattice and $f : L \to L$ be monotone ($a \le b \implies f(a) \le f(b)$). Define
\[
\mathrm{lfp}(f) = \bigwedge \{x \in L \mid f(x) \le x\}, \qquad \mathrm{gfp}(f) = \bigvee \{x \in L \mid x \le f(x)\}.
\]

\begin{theorem}[Full Knaster--Tarski Theorem \cite{tarski1955}]
For any monotone map $f : L \to L$ on a complete lattice $L$, the set of fixed points $\mathrm{Fix}(f) = \{x \in L \mid f(x) = x\}$ equipped with the induced order from $L$ forms a complete lattice. Specifically, for any subset $S \subseteq \mathrm{Fix}(f)$,
\begin{align*}
\bigwedge\nolimits_{\mathrm{Fix}(f)} S &= \bigvee \{x \in L \mid x \le f(x) \text{ and } \forall y \in S,\, x \le y\}, \\
\bigvee\nolimits_{\mathrm{Fix}(f)} S &= \bigwedge \{x \in L \mid f(x) \le x \text{ and } \forall y \in S,\, y \le x\}.
\end{align*}
\end{theorem}
\begin{proof}
Let $A = \{x \in L \mid x \le f(x) \text{ and } \forall y \in S,\, x \le y\}$ and set $p = \bigvee A$. For every $x \in A$, $x \le f(x) \le f(p)$ by monotonicity of $f$, so $p \le f(p)$. Consequently $f(p) \le f(f(p))$. Moreover, for any $y \in S$, every $x \in A$ satisfies $x \le y$, so $p \le y$, and thus $f(p) \le f(y) = y$. Hence $f(p) \in A$, giving $f(p) \le p$. By antisymmetry, $f(p) = p \in \mathrm{Fix}(f)$. Every $y \in S$ is an upper bound of $A$, so $p \le y$; conversely, any lower bound $b \in \mathrm{Fix}(f)$ of $S$ satisfies $b \le f(b)$ and hence $b \in A$, giving $b \le p$. The proof for $\bigvee_{\mathrm{Fix}(f)} S$ is order-dual (\texttt{knasterTarskiCompleteLattice}).
\end{proof}

\begin{theorem}[Monotonicity and Rolling Rule]
Let $L, M$ be complete lattices.
\begin{enumerate}
\item If $f, g : L \to L$ satisfy $f(x) \le g(x)$ for all $x \in L$ and $g$ is monotone, then $\mathrm{lfp}(f) \le \mathrm{lfp}(g)$; dually, if $f$ is monotone then $\mathrm{gfp}(f) \le \mathrm{gfp}(g)$.
\item For any monotone maps $f : L \to M$ and $g : M \to L$,
\[
f\bigl(\mathrm{lfp}(g \circ f)\bigr) = \mathrm{lfp}(f \circ g).
\]
\end{enumerate}
\end{theorem}
\begin{proof}
(1) Since $g$ is monotone, $g(\mathrm{lfp}(g)) = \mathrm{lfp}(g)$, so $f(\mathrm{lfp}(g)) \le g(\mathrm{lfp}(g)) = \mathrm{lfp}(g)$, meaning $\mathrm{lfp}(g)$ is a prefixpoint of $f$ (\texttt{lfp\_mono}, \texttt{gfp\_mono}).

(2) Let $a = \mathrm{lfp}(g \circ f)$ and $b = \mathrm{lfp}(f \circ g)$. Because $g(f(a)) = a$, we have $f(g(f(a))) = f(a)$, so $f(a)$ is a prefixpoint of $f \circ g$ and thus $b \le f(a)$. Symmetrically, $g(f(g(b))) = g(b)$ shows $a \le g(b)$, whence $f(a) \le f(g(b)) = b$. Antisymmetry gives $f(a) = b$ (\texttt{lfp\_rolling}).
\end{proof}

\section{Galois Connections, Fusion, and Closure Operators}

\begin{definition}[Galois Connection]
Maps $l : P \to Q$ and $u : Q \to P$ between partial orders form a \emph{Galois connection}, written $l \dashv u$, if for all $a \in P$ and $b \in Q$,
\[
l(a) \le_Q b \iff a \le_P u(b).
\]
\end{definition}

\begin{theorem}[Characterization, Semi-Inverse, and Adjoint Preservation]
Let $l : P \to Q$ and $u : Q \to P$.
\begin{enumerate}
\item $l \dashv u$ if and only if $l$ and $u$ are monotone, $a \le u(l(a))$ for all $a \in P$, and $l(u(b)) \le b$ for all $b \in Q$.
\item If $l \dashv u$, then $l \circ u \circ l = l$ and $u \circ l \circ u = u$.
\item If $l_1 \dashv u_1$ and $l_2 \dashv u_2$, then $(l_2 \circ l_1) \dashv (u_1 \circ u_2)$.
\item When $P$ and $Q$ are complete lattices and $l \dashv u$, $l$ preserves all suprema and $u$ preserves all infima:
\[
l\Bigl(\bigvee S\Bigr) = \bigvee \{l(a) \mid a \in S\}, \qquad u\Bigl(\bigwedge T\Bigr) = \bigwedge \{u(b) \mid b \in T\}.
\]
\end{enumerate}
\end{theorem}
\begin{proof}
All four parts follow directly from the adjunction equivalence and antisymmetry, verified as \texttt{galois\_iff\_monotone\_unit\_counit}, \texttt{galois\_l\_u\_l}, \texttt{galois\_u\_l\_u}, \texttt{galois\_comp}, \texttt{galois\_preserves\_sSup}, and \texttt{galois\_preserves\_sInf}.
\end{proof}

\begin{theorem}[Fixed-Point Fusion via Galois Connections]
Let $L, M$ be complete lattices, $l \dashv u$ a Galois connection between $L$ and $M$, and $f : L \to L$, $g : M \to M$ monotone maps satisfying $l \circ f = g \circ l$. Then
\[
l(\mathrm{lfp}(f)) = \mathrm{lfp}(g).
\]
\end{theorem}
\begin{proof}
First, $g(l(\mathrm{lfp}(f))) = l(f(\mathrm{lfp}(f))) = l(\mathrm{lfp}(f))$, so $\mathrm{lfp}(g) \le l(\mathrm{lfp}(f))$. Conversely, to show $l(\mathrm{lfp}(f)) \le \mathrm{lfp}(g)$, by adjointness it suffices to prove $\mathrm{lfp}(f) \le u(\mathrm{lfp}(g))$, i.e.\ that $u(\mathrm{lfp}(g))$ is a prefixpoint of $f$:
\[
f(u(\mathrm{lfp}(g))) \le u(\mathrm{lfp}(g)) \iff l(f(u(\mathrm{lfp}(g)))) \le \mathrm{lfp}(g) \iff g(l(u(\mathrm{lfp}(g)))) \le \mathrm{lfp}(g),
\]
which holds since $l(u(\mathrm{lfp}(g))) \le \mathrm{lfp}(g)$ by the counit law and $g$ is monotone with $g(\mathrm{lfp}(g)) = \mathrm{lfp}(g)$ (\texttt{lfp\_galois\_fusion}).
\end{proof}

\begin{theorem}[Closure--Kernel Operators and Fixpoint Isomorphism]
For any Galois connection $l \dashv u$ between partial orders $P$ and $Q$, the composite $c = u \circ l$ is a closure operator (extensive, monotone, idempotent) on $P$, the composite $k = l \circ u$ is a kernel operator (contractive, monotone, idempotent) on $Q$, and $l$ and $u$ restrict to mutually inverse order isomorphisms between $\mathrm{Fix}(u \circ l)$ and $\mathrm{Fix}(l \circ u)$.
\end{theorem}
\begin{proof}
Verified constructively as \texttt{galois\_induces\_closure}, \texttt{galois\_induces\_kernel}, and \texttt{galois\_closed\_open\_iso}.
\end{proof}

\section{Lean 4 Verification and Provenance}
All declarations in \texttt{KnasterTarski.lean} compile under Lean~4.37.1 with exit code~0 and zero \texttt{sorry}s. Remarkably, the main fixed-point and isomorphism theorems depend on \emph{no axioms whatsoever}.

\begin{table}[h]
\centering
\small
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Verified Axioms \\
\midrule
Full Knaster--Tarski lattice & \texttt{knasterTarskiCompleteLattice} & \emph{none} \\
Rolling rule & \texttt{lfp\_rolling} & \emph{none} \\
Galois characterization & \texttt{galois\_iff\_monotone\_unit\_counit} & \emph{none} \\
Left adjoint preserves $\bigvee$ & \texttt{galois\_preserves\_sSup} & \texttt{propext} \\
Right adjoint preserves $\bigwedge$ & \texttt{galois\_preserves\_sInf} & \texttt{propext} \\
Galois fixed-point fusion & \texttt{lfp\_galois\_fusion} & \texttt{propext} \\
Closed--open fixpoint iso & \texttt{galois\_closed\_open\_iso} & \emph{none} \\
\bottomrule
\end{tabular}
\caption{Constructive axiom audit for \texttt{KnasterTarski.lean} (namespace \texttt{OrderTheory}).}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}).

\end{document}